\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Polytopes Whose Vertices Split into Three Antipodal Sets Satisfy Hadwiger's (1957) Illumination Conjecture},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\usepackage{array,tikz}
\usetikzlibrary{shapes.geometric}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\I}{\mathcal I}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\card}{\#}

\title[Illumination with three antipodal sets]{Polytopes Whose Vertices Split into Three Antipodal Sets Satisfy Hadwiger's (1957) Illumination Conjecture}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25725073}{December 28, 2026, 18:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JJKJG.TWZJV}{mathpreprints.org/JJKJG.TWZJV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture says that the boundary of every convex body in $\mathbb{R}^d$ can be illuminated by at most $2^d$ directions, and that $2^d$ directions are necessary only for parallelotopes. We prove this for every polytope whose vertices split into three antipodal sets, that is, into three classes such that no direction illuminates two vertices of the same class. One direction may illuminate three vertices of different classes. More generally, let $X$ be a finite set of boundary points of a convex body $K$ that has such a division into three classes. We prove that the least number of directions illuminating $X$ is at most the volume of $K+X$ divided by the volume of $K$. This ratio is at most $2^d$, and $2^d$ directions are necessary precisely when $K$ is a parallelotope and $X$ contains all its vertices. For such $X$ the least number of directions is also at most the mass of the least measure that dominates all translates by the points of $X$ of any one probability measure on the interior of $K$. A condition on supporting planes allows a fourth class. Without any division into classes, we prove the volume bound when each supporting linear function needed to test illumination takes at most two values on $X$, and under two weaker conditions on the order of these values, with the equality cases. Finally, the volume ratio is at least three for every set of vertices of a polytope that cannot be illuminated by two directions, if the linear function of each facet takes at most four values on the vertices. The proofs count translates of the points that a list of directions, one for each point of a chosen subset of $X$, leaves unilluminated.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JJKJG.TWZJV}{mathpreprints.org/JJKJG.TWZJV} and \href{https://github.com/david44hello/paper_hadwiger_three_antipodal_classes/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 18:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25725073}{doi:10.5281/zenodo.25725073} (latest \href{https://doi.org/10.5281/zenodo.25725072}{25725072}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_three_antipodal_classes/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_three_antipodal_classes/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $K$ be a convex body in $\R^d$, $d\ge1$, that is, a compact convex set
with nonempty interior $U$. A vector $v$ \emph{illuminates} a boundary
point $x\in\partial K$ when $x+sv\in U$ for some $s>0$. All sufficiently
small positive steps then work. We also call such a vector a \emph{light}
and say that it \emph{serves} $x$. The \emph{illumination number} $\I(K)$
is the minimum number of lights that together serve the whole boundary.

A \emph{parallelotope} is an invertible affine image of the cube $[0,1]^d$.
Its illumination number is $2^d$. The illumination conjecture says that
$\I(K)\le2^d$ for every convex body, and that equality holds only for
parallelotopes. Hadwiger \cite{H} asked the question in 1957 for coverings by
translates of the interior, Gohberg and Markus \cite{GM} stated the conjecture for
coverings by smaller homothetic copies, and Boltyanski \cite{Bo} proved that
the least number of such copies is $\I(K)$. Levi \cite{L} had settled the
plane. In dimension three the bound of eight is due to Aiger, Har-Peled and
\v{Z}u\v{z}i\'c \cite{AHZ}. In every dimension Gorodzha \cite{Go} proves the
sharp bound $2^d$, with its equality case, for fractional illumination, and Korsky \cite{Ko}
proves $\I(K)\le Cd\,2^d$ with an absolute constant $C$.

For a finite set $X\subset\partial K$ let $m(X)$ be the minimum number of lights
that together serve all points of $X$, and set
\[
 V(X)=\frac{\vol(K+X)}{\vol K},\qquad K+X=\bigcup_{x\in X}(K+x).
\]
Both quantities vanish for the empty set. We call the points of $X$ \emph{targets}
or \emph{labels}. Since $K+X\subseteq2K$, we always have $V(X)\le2^d$.
We study when
\begin{equation}\label{goal}
 m(X)\le V(X).
\end{equation}
A light serving a point with positive coefficient in a convex combination also serves
the combination if this lies on the boundary, by scaling the step by the coefficient. Hence $\I(K)=m(X)$ if $K$ is a polytope with
vertex set $X$, and \eqref{goal} for this set $X$ gives $\I(K)\le2^d$. We do not know whether
\eqref{goal} holds for every finite set of boundary points of every convex body.
Table~\ref{tab:results} lists hypotheses under which it is known. This paper adds
two kinds of hypotheses. The first divides $X$ into three classes. The second concerns the values
on $X$ of the affine functions that support $K$ at the targets.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}@{}}
\toprule
Finite sets $X\subset\partial K$ with $m(X)\le V(X)$ & Equality and consequences & Source\\
\midrule
\multicolumn{3}{@{}l}{\emph{Known before}}\\
no direction illuminates three points of $X$ & conjecture with equality case for such polytopes & \cite[Thm.~1.1]{D}\\
all $X$, if $K$ is a simplex & & \cite[Prop.~12.1]{D}\\
all $X$, if $K$ is a product of ellipsoids and symmetric lattice tiles, or an ellipsoidal cone or frustum & & \cite[Thms.~1.1, 1.2]{P}\\
\midrule
\multicolumn{3}{@{}l}{\emph{This paper}}\\
$X$ is a union of three antipodal sets & conjecture with equality case for such polytopes & Theorems~\ref{body}, \ref{measure}\\
$X$ is a union of four such sets, with a condition on supporting slacks & & Theorem~\ref{four}\\
each slack of a sufficient family of supporting slacks takes at most two values on $X$ & equality exactly for antipodal sets $X$ & Theorem~\ref{binary}\\
two conditions on the order of these values & equality determined in \eqref{equal} & Theorem~\ref{order}\\
$X$ consists of vertices of a three-level polytope, and without one antipodal subset its compatibility graph is a disjoint union of cliques & & Corollary~\ref{threelevel}\\
\bottomrule
\end{tabular}
\caption{Hypotheses under which the least number $m(X)$ of directions illuminating $X$
is known to be at most the volume ratio $V(X)=\vol(K+X)/\vol K$.}
\label{tab:results}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.35,
 ca/.style={circle,draw=black,fill=blue!65!black,inner sep=0pt,minimum size=6.5pt},
 cb/.style={rectangle,draw=black,fill=orange!90!black,inner sep=0pt,minimum size=6pt},
 cc/.style={diamond,draw=black,fill=white,inner sep=0pt,minimum size=8.5pt}]
\coordinate (vmmz) at (-0.323,0.761);
\coordinate (vmzm) at (0.527,-0.364);
\coordinate (vmzp) at (0.527,1.303);
\coordinate (vmpz) at (1.377,0.178);
\coordinate (vzmm) at (-0.85,-0.542);
\coordinate (vzmp) at (-0.85,1.125);
\coordinate (vzpm) at (0.85,-1.125);
\coordinate (vzpp) at (0.85,0.542);
\coordinate (vpmz) at (-1.377,-0.178);
\coordinate (vpzm) at (-0.527,-1.303);
\coordinate (vpzp) at (-0.527,0.364);
\coordinate (vppz) at (0.323,-0.761);
\fill[black!12] (vppz)--(vpzp)--(vzpp)--cycle;
\draw[densely dotted,black!50] (vmmz)--(vmzm) (vmmz)--(vmzp) (vmmz)--(vzmm) (vmmz)--(vzmp) (vmzm)--(vmpz) (vmzm)--(vzmm) (vmzm)--(vzpm) (vzmm)--(vpmz) (vzmm)--(vpzm);
\draw[semithick,black!80] (vmzp)--(vmpz) (vmzp)--(vzmp) (vmzp)--(vzpp) (vmpz)--(vzpm) (vmpz)--(vzpp) (vzmp)--(vpmz) (vzmp)--(vpzp) (vzpm)--(vpzm) (vzpm)--(vppz) (vzpp)--(vpzp) (vzpp)--(vppz) (vpmz)--(vpzm) (vpmz)--(vpzp) (vpzm)--(vppz) (vpzp)--(vppz);
\node[ca] at (vmmz) {}; \node[ca] at (vmpz) {}; \node[ca] at (vpmz) {}; \node[ca] at (vppz) {};
\node[cb] at (vmzm) {}; \node[cb] at (vmzp) {}; \node[cb] at (vpzm) {}; \node[cb] at (vpzp) {};
\node[cc] at (vzmm) {}; \node[cc] at (vzmp) {}; \node[cc] at (vzpm) {}; \node[cc] at (vzpp) {};
\draw[thin,black!60] (vppz)++(0.05,-0.06)--(0.62,-1.55) node[below,font=\footnotesize,black,inner sep=1.5pt] {$(1,1,0)$};
\draw[thin,black!60] (vpzp)++(-0.07,0.02)--(-1.75,0.62) node[left,font=\footnotesize,black,inner sep=1.5pt] {$(1,0,1)$};
\draw[thin,black!60] (vzpp)++(0.06,0.04)--(1.75,1.0) node[right,font=\footnotesize,black,inner sep=1.5pt] {$(0,1,1)$};
\end{tikzpicture}
\caption{The twelve vertices of a cuboctahedron in three antipodal sets, shown by circles,
squares and diamonds. The direction $-(1,1,1)$ illuminates all three vertices of the shaded triangle.}
\label{fig:cubo}
\end{figure}

\subsection*{Three antipodal classes}
Two distinct targets are \emph{compatible} if one light serves both. Otherwise
they are \emph{antipodal} in $K$, that is, they lie on two opposite parallel supporting
hyperplanes of $K$ (see Section~\ref{sec:prelim}). The \emph{compatibility graph} of $X$ has the
targets as its vertices and joins the compatible pairs. A set of pairwise antipodal points is called an \emph{antipodal set}. A proper coloring of this graph
divides $X$ into antipodal sets, one for each color. We say that the graph is
three-colorable if three colors suffice. Two targets served by one light then always have different colors.

\begin{theorem}\label{body}
Let $X$ be a finite set of boundary points of a convex body $K$ in $\R^d$.
If the compatibility graph of $X$ is three-colorable, then
$m(X)\le2^d$. Equality holds exactly when $K$ is a parallelotope
and $X$ contains all its vertices.
\end{theorem}

By the remark on convex combinations it suffices to color the vertices of $\conv X$.
For the vertex set of a polytope we obtain the illumination conjecture.

\begin{corollary}\label{cor:polytopes}
Let $K$ be a $d$-dimensional convex polytope whose vertices can be divided into
three classes such that no direction illuminates two vertices of the same class.
Then $\I(K)\le2^d$, with equality precisely when $K$ is a parallelotope.
\end{corollary}

One direction can serve three targets of different colors. An example is the cuboctahedron
\[
 \{x\in\R^3:\ |x_i|\le1\ (i=1,2,3),\ |x_1|+|x_2|+|x_3|\le2\}
\]
in Figure~\ref{fig:cubo}. Its twelve vertices are the points with one coordinate zero and
the other two equal to $\pm1$. Two vertices with the same zero coordinate have opposite signs in another
coordinate, so they are antipodal, and the position of the zero gives a coloring with three colors.
The direction $-(1,1,1)$ serves the three vertices $(1,1,0)$, $(1,0,1)$ and $(0,1,1)$.
The products of the cuboctahedron with cubes have the same two properties in every dimension $d\ge3$.
The sets $X$ of which no direction serves three points, without an assumption on colors, are treated in \cite{D}.

We prove a stronger statement, in which any probability measure on $U$ replaces
normalized volume. Let $\mu$ be a Borel probability with $\mu(U)=1$, and let
$\mu_x$ be its translate by $x$, that is, the law of $t+x$ for $t$ of law $\mu$. For finite $X$ put
\[
 V_\mu(X)=\int\max_{x\in X}\rho_x\,d\nu,\qquad \nu=\sum_{x\in X}\mu_x,\qquad \rho_x=\frac{d\mu_x}{d\nu},
\]
and $V_\mu(\varnothing)=0$. This is the least mass of a measure that is at least every $\mu_x$ on all Borel
sets, and any other finite reference measure with respect to which all $\mu_x$ are absolutely continuous gives the same value.
If $\mu$ is normalized volume on $K$, then $V_\mu(X)=V(X)$.

\begin{theorem}\label{measure}
If the compatibility graph of $X$ is three-colorable, then
$V_\mu(X)\ge m(X)$ for every Borel probability $\mu$ with $\mu(U)=1$. For any compatible pair $u,v\in X$ let
$E$ consist of those $t\in U$ for which each of $t+u,t+v$ lies in
just one of the open translates $U+x$, $x\in X$. Then
\[
 V_\mu(X)\ge m(X)+\mu(E)/2 .
\]
\end{theorem}

The gain $\mu(E)/2$ can vanish although $X$ contains a compatible pair. For the four vertices of a square
and the midpoint of one edge we have $m(X)=V(X)=4$, and the midpoint is compatible with both ends of its edge.

For a fixed list $Q\subseteq X$ and $t\in U$ let $W(t)$ be the
set of targets served by none of the vectors $t-q$, $q\in Q$. The next statement
does not need a coloring of all of $X$.

\begin{theorem}\label{list}
If $W(t)$ induces a bipartite compatibility graph for every $t\in U$,
then for every Borel probability $\mu$ with $\mu(U)=1$
\[
 V_\mu(X)-V_\mu(Q)\ge\int m(W(t))\,d\mu(t)
                     \ge m(X)-\card Q .
\]
\end{theorem}

If $Q$ is one of three color classes, then $V_\mu(Q)=\card Q$, because the translates $U+q$ are disjoint,
and $W(t)\subseteq X\setminus Q$ has a bipartite graph. This gives the first statement of Theorem~\ref{measure}.

\subsection*{A fourth class}
A \emph{supporting slack} is a nonconstant affine function $f\ge0$ on $K$ that attains the value zero there.
We write $L_f$ for its linear part. At each target choose a collection of supporting slacks that vanish at
this target and have maximum one on $K$. Say that a vector \emph{passes} at a target if the linear parts of all
slacks chosen there are strictly positive on the vector. We require that
the targets at which any one vector passes can be served by one light. The collections of all such slacks
satisfy this by separation, and for a polytope it is enough to take
the slacks of the facets through the target.

\begin{theorem}\label{four}
Suppose that $X=Q\sqcup T\sqcup R$, where $T$ is pairwise antipodal and the compatibility graph of $R$ is bipartite.
For each $a\in T$ and each target $j\in R$ compatible with $a$, consider
each chosen slack $f$ at $a$ for which $f(q)>f(j)$ at some
$q\in Q$ compatible with $a$. Suppose that for every finite sequence
$i_1,\ldots,i_n$ of targets in $R$ compatible with $j$, with repetitions allowed,
\begin{equation}\label{margin}
 \sum_{k=1}^n(f(i_k)-f(j))<1
 \quad\Longrightarrow\quad
 \sum_{k=1}^n(f(i_k)-f(j))\le f(j).
\end{equation}
Then $V_\mu(X)-V_\mu(Q)\ge m(X)-\card Q$ for every Borel probability $\mu$ with $\mu(U)=1$.
If $Q$ is pairwise antipodal too, then $V_\mu(X)\ge m(X)$, and the
gain of Theorem~\ref{measure} holds for compatible $u,v\in R$.
Suppose finally that for every compatible pair in $X$ there is a partition of this kind, with $Q$ pairwise antipodal,
whose last part $R$ contains the pair. The partition may depend on the pair. If $X$ has no compatible pair, no partition is needed.
Then the conclusion of Theorem~\ref{body} holds for $X$.
\end{theorem}

For instance, \eqref{margin} holds when the slacks chosen at the points of $T$
take only the values $0,1/2,1$ on $R$ and are positive at each point
of $R$ that is compatible with the target where the slack was chosen. Indeed the sum is then
a multiple of $1/2$. No condition on the values on $Q$ is needed. We do not know whether
\eqref{goal} holds for every $X$ with a four-colorable compatibility graph.

\subsection*{Conditions on supporting functions}
We now assume nothing on colors. Let $Z\subseteq X$. A family
of supporting slacks, each vanishing at some point of $Z$, is \emph{sufficient} for $Z$ if a vector $v$ serves
each target $i\in Z$ for which $L_f(v)>0$ holds for every member $f$ of the family with
$f(i)=0$. The converse is automatic, and a sufficient family has a member that vanishes at $i$ for each $i\in Z$. All supporting slacks that vanish at points
of $Z$ form a sufficient family, by separation of the ray from $U$ in case of
failure. For polytopes the slacks of the facets through points of $Z$ suffice.

\begin{theorem}\label{binary}
If a family of supporting slacks that take at most two values
each on $X$ is sufficient for $X$, then $m(X)\le V(X)$. Equality holds exactly when
the points of $X$ are pairwise antipodal in $K$.
\end{theorem}

We give two extensions with an arbitrary reference list $Q\subseteq X$.
Put $R=X\setminus Q$ and consider the bound
\begin{equation}\label{inc}
 V(X)\ge V(Q)+\max\{0,m(X)-\card Q\}.
\end{equation}
It gives $V(X)\ge m(X)$ when $Q$ is pairwise antipodal,
including $Q=\varnothing$.

\begin{theorem}\label{order}
Either of the following conditions on a sufficient family for $R$
implies \eqref{inc}.
\begin{enumerate}
\item For any compatible $i,j\in R$ and any common light $v$ of $i$ and $j$,
no two slacks $f$ of the family with $f(i),f(j)>0$ and $L_f(v)<0$ give
strictly opposite comparisons between $f(i)$ and $f(j)$.
\item There is a total order on $R$ for which no three distinct targets
$i,j,k$ with $i$ earlier than $j$ and both pairs $ij,jk$ compatible
have a slack in the family satisfying $0=f(k)<f(j)<f(i)$.
\end{enumerate}
\end{theorem}

Under either condition with $Q=\varnothing$ and $X\ne\varnothing$,
let $P$ denote the vertex set of $\conv X$. We will prove
\begin{equation}\label{equal}
 m(X)=V(X)\quad\Longleftrightarrow\quad
 P\text{ is pairwise antipodal in }K\ \text{and}\ K+P=K+X.
\end{equation}
Thus the comparison is strict for targets in convex position
with even one compatible pair. Extra targets matter in general.
In a square the endpoints and midpoint of one edge require two
directions and have volume ratio two, since the two endpoint
translates cover the midpoint translate.

The first condition allows one arbitrary slack among two-valued
ones, or even two arbitrary slacks with oppositely proportional
linear parts. The second gives a graph criterion. A \emph{facet slack} of a polytope is a supporting slack that vanishes on
a facet. It is unique up to a positive factor. A polytope is
called $r$-level here if each facet slack takes at most $r$
values on its vertices.

\begin{corollary}\label{threelevel}
Let $K$ be a three-level polytope, let $X$ be a set of vertices of $K$, and let $Q\subseteq X$. If the closed neighborhoods of the two ends of every edge
of the compatibility graph of $R=X\setminus Q$ are comparable by inclusion, then \eqref{inc} holds. In particular,
$m(X)\le V(X)$ if deletion of a pairwise antipodal set from $X$ leaves a compatibility
graph that is a disjoint union of cliques.
\end{corollary}

For the next bound, a unit outward normal $u$ of $K$ at a target $x$ satisfies
$u(x)=h_K(u)=\max_K u$, where we view $u$ as a linear functional.
A collection of normals is \emph{balanced} if its convex hull contains zero.

\begin{theorem}\label{levels}
Suppose that $m(X)\ge3$. If there is a balanced collection of unit
outward normals at targets, each taking at most three values on $X$,
then $V(X)\ge3$.
Moreover, if $K$ is a four-level polytope, then $V(X)\ge3$ for every set $X$ of vertices of $K$ with $m(X)\ge3$.
\end{theorem}

This is a threshold result. It gives no further unit when four or more
directions are needed. Section~\ref{sec:two} contains a similar criterion for two units
of volume outside the translates of a reference list.

\subsection*{The proofs}
All bounds start from a list $Q\subseteq X$, which may be empty. For $t\in U$ the vectors $t-q$, $q\in Q$, serve $Q$.
Points $t+i$ with $i\in W(t)$ lie outside $U+Q$. If we select such points for every $t$ and
control how often two of them coincide, their number gives additional volume. When $Q$ is one of three color classes,
the coincidences form paths and even cycles, and we lose nothing by sharing each point equally among its users
(Section~\ref{sec:collisions}). In the equality case every edge of $K$ joins antipodal vertices.
Then all two-dimensional faces are parallelograms, and projection along an edge shows that $K$ is a prism over a parallelotope
(Section~\ref{sec:rigidity}). A fourth class is handled by a second list (Section~\ref{sec:lists}).
In Section~\ref{sec:several} we select only some targets $i\in W(t)$, whose vectors $t-i$ still serve all of $W(t)$.
The threshold in Theorem~\ref{levels} comes from linear equations on an integer grid
(Sections~\ref{sec:grid} and~\ref{sec:three}).

\subsection*{Earlier work}
Schejter \cite[Section 2]{S} uses translates in the illumination
problem. Lemma 3 there proves, by a count on a planar lattice, that three translates of $K$ with affinely independent centers have a union of more than
twice the volume of $K$ if no translate of the three centers lies in $U$. Sections~\ref{sec:grid}--\ref{sec:two} also count on integer grids.
The selection of one target of $W(t)$ for each $t$ by a fixed priority, and the count of
all unserved targets, are taken from \cite[Lemma 7.1 and Section 2]{D}.
Artstein-Avidan, Falah and Slomka \cite[Lemma 2.2]{V} prove that the faces of a polytope $K$ with
$K+X=2K$, where $X$ is its vertex set, have the same property. We use this fact in Section~\ref{sec:rigidity}, as in
\cite[Section 6]{D}. All other arguments are included below.

\section{Preliminaries}\label{sec:prelim}

\subsection{Compatible and antipodal pairs}\label{sec:pairs}
Two targets are compatible precisely when a common translation takes
both into $U$, by using the same small step at both.
Equivalently the two corresponding translates of $U$ intersect. Indeed, if $p$ lies in $(U+x)\cap(U+y)$, then $p-x-y$ takes both $x$ and $y$ into $U$, and the converse is the same computation.
Their failure to intersect is equivalent to antipodality.
To see this, separate the two open translates. This gives a functional
whose difference on the two targets is at least its width on $K$.
The converse follows using the same functional.

\subsection{From finite sets to measures}\label{sec:transfer}
For a finite set $F\subset U$ write $F+X$ for the set of all sums $t+x$ with $t\in F$ and $x\in X$.
We call $t$ an \emph{input} and $t+x$ an \emph{output}, and say that $t$ \emph{uses} the output $t+x$. An output can have several users.

\begin{lemma}\label{transfer}
Let $Q\subseteq X$, let $X$ be nonempty, and let $b$ be a bounded nonnegative Borel
function on $U$. Suppose that every finite $F\subset U$ satisfies
\begin{equation}\label{finite}
 \card\big((F+X)\setminus(U+Q)\big)\ge \sum_{t\in F}b(t).
\end{equation}
Then $V_\mu(X)-V_\mu(Q)\ge\int b\,d\mu$ for every Borel probability $\mu$ with $\mu(U)=1$.
\end{lemma}
\begin{proof}
Since $F+Q\subseteq U+Q$, the hypothesis gives $\card(F+X)-\card(F+Q)\ge\sum_{t\in F}b(t)$.
Now let $p\ge0$ be a weight on finitely many points of $U$. Apply this inequality at each level $l\ge0$ to the set
of points with weight greater than $l$, and integrate over $l$. Each output counts with the largest weight
among its representations, and we get
\begin{equation}\label{weighted}
 \sum_{y}\max_{\substack{t+x=y\\ x\in X}}p(t)-\sum_{y}\max_{\substack{t+q=y\\ q\in Q}}p(t)\ge\sum_{t}b(t)p(t).
\end{equation}

Take a basis over the rationals of the rational span of all differences of labels in $X$. Divide its vectors
by a common positive integer, so that these differences have integer coordinates. Let $G=G_N$ be the
set of integer combinations of the basis vectors with coefficients between $-N$ and $N$. They are distinct.
In rank zero take $G=\{0\}$. The finitely many shifts of the box $G$ relative to any one of them affect only
bounded layers. Hence, as $N$ tends to infinity,
\begin{equation}\label{boxes}
 \frac{\card(G+X)}{\card G}\longrightarrow1,\qquad
 \frac{1}{\card G}\,\card\Big(\bigcap_{q\in Q}(G+q)\Big)\longrightarrow1\quad(Q\ne\varnothing).
\end{equation}

For $g\in G$ let $\lambda_g$ be the law of $t-g$ for $t$ of law $\mu$. Put $\lambda=\sum_{g\in G}\lambda_g$ and
$p_g=d\lambda_g/d\lambda$. For $\lambda$-almost every $u$ all points $u+g$ with $p_g(u)>0$ lie in $U$. Give $u+g$ the weight $p_g(u)$,
apply \eqref{weighted}, and integrate with respect to $\lambda$. With $b=0$ outside $U$ the right side becomes
\[
 \sum_{g\in G}\int b(u+g)p_g(u)\,d\lambda(u)=\card G\int b\,d\mu .
\]
The outputs are the points $u+z$ with $z\in G+X$. If $g+x=z$, then $\lambda_g$ is the translate of $\mu_x$ by $-z$.
Thus the integrated maximum at $u+z$ is at most $V_\mu(X)$ in the first sum of \eqref{weighted}. In the second sum it is exactly
$V_\mu(Q)$ if $z-q\in G$ for all $q\in Q$, because then all labels of $Q$ occur, and it is nonnegative for every other $z$. Hence for nonempty $Q$
\[
 \card(G+X)\,V_\mu(X)-\card\Big(\bigcap_{q\in Q}(G+q)\Big)V_\mu(Q)\ge\card G\int b\,d\mu .
\]
For empty $Q$ omit the second term. Divide by $\card G$ and use \eqref{boxes}.
\end{proof}

\section{Collisions on the last two classes}\label{sec:collisions}

\begin{lemma}\label{local}
For each $t\in F$ take $B(t)\subseteq X$ inducing a bipartite
compatibility graph, where $F\subset U$ is finite. Use outputs $t+i$ for $i\in B(t)$. Suppose
that whenever two used outputs coincide, say $t+i=s+j$,
both labels belong to both sets $B(t),B(s)$. Split one unit equally
among the users of each distinct output. Then each input $t$ gets
at least $m(B(t))$ units. If two compatible labels in $B(t)$
both have exclusive outputs, that is, $t+u$ and $t+v$ for these labels $u,v$ each lie in just one of the open translates $U+x$, $x\in X$,
the input gets at least half a unit more.
\end{lemma}
\begin{proof}
Three users of the same output would give three distinct labels in
each of the corresponding sets. Since their open translates meet,
this makes a triangle, which is impossible.

At $t$, draw an arrow $j\to i$ for distinct members of $B(t)$
when $t+i-j\in F$. Two arrows into $i$ give three translates
through $t+i$. Two arrows out of $j$ give three targets served by
$t-j$. Both are impossible. Thus the arrows form paths, including
isolated vertices, and even cycles, counting a reciprocal pair
as a cycle of length two.

Write $e$ for the number of arrows. Each shared output at $t$
gives an incoming arrow, so the input gets at least
$\card B(t)-e/2$. On a path of $k$ arrows one can select
$\lceil k/2\rceil$ disjoint pairs by alternation. On an even cycle
take half the edges. Each pair can be lit together, so
$m(B(t))\le\card B(t)-e/2$, with an extra half saved when some
path has odd length.

Labels with exclusive outputs have indegree zero. If all paths
have even length, choose the alternating pairs leaving the start
of every path free. Thus two compatible labels with exclusive outputs
can be paired in addition, saving another whole unit in this case.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{list} and \ref{measure}]
For $X=\varnothing$ all terms vanish, so let $X\ne\varnothing$. Use $B(t)=W(t)$. All used outputs avoid $U+Q$, since $t+i-q\in U$
would give a light at $i$. At a collision $t+i=s+j$, if $t-q$
lit $j$ then $s-q=t-q+i-j$ would light $j$ too. Indeed combine
$j+\varepsilon(t-q)\in U$ with $i$ in proportions
$1:\varepsilon$. This contradicts $j\in W(s)$. Interchanging
the roles gives both inclusions in Lemma~\ref{local}.
Thus \eqref{finite} holds with $b(t)=m(W(t))$. This function is
Borel since the individual illumination tests are open and there
are only finitely many subsets. The fixed list and a cover of
$W(t)$ suffice for $X$, proving Theorem~\ref{list} by Lemma~\ref{transfer}.

In a proper three-coloring take one color as $Q$, using the color
of neither $u$ nor $v$ when a compatible pair is specified.
The open translates at $Q$ are disjoint, so $V_\mu(Q)=\card Q$.
For $t\in E$, if both labels are in $W(t)$ use the additional
half in Lemma~\ref{local}. Otherwise at least one of their outputs
is unused and lies outside $U+Q$ by exclusivity. These extra outputs
are distinct, even as $t$ varies. The set $E$ is Borel, since it is a Boolean combination of finitely many open sets. Thus we can add
$\mathbf 1_E(t)/2$ to $b(t)$ before we apply Lemma~\ref{transfer}. This proves
Theorem~\ref{measure}.
\end{proof}

\section{Rigidity at the body bound}\label{sec:rigidity}

\begin{proof}[Proof of Theorem~\ref{body}]
For normalized volume use $K+X\subseteq 2K$ and
Theorem~\ref{measure}. Suppose $m(X)=2^d$. Replace $X$ by the
vertices of its convex hull, preserving $m$ and the coloring. Now
$K+X$ fills $2K$ by equality of volumes and closedness, since every
nonempty relatively open subset of $2K$ has positive volume.
For each extreme point $x$ of $K$, writing $2x$ as a sum forces
$x\in X$. Hence $K=\conv X$ is a polytope with vertex set $X$.

Suppose some edge $[u,v]$ of $K$ has compatible endpoints.
For every vertex $j\ne u$ the point $u+u-j$ is outside $K$ by
extremality. For $j$ outside $\{u,v\}$ the point $u+v-j$ is
outside $K$, by evaluating a functional exposing the edge.
Choose a facet containing $v$ but not $u$, possible since the
facets through $v$ intersect in $v$. For an interior point $w$
sufficiently close to $v$, the direction $w-u$ strictly increases
the outward normal functional of that facet. Put
$t=u+\varepsilon(w-u)$ for small $\varepsilon>0$.
Then $t\in U$ and $t+v-u$ lies beyond that facet. All the preceding
exclusions persist with $t$ in place of the first $u$, by closedness
and finiteness. Therefore $t+u$ lies only in $U+u$ and $t+v$ lies only in $U+v$, so $t$ and an open neighborhood lie in $E$,
contradicting equality by Theorem~\ref{measure}.

Thus every edge has antipodal endpoints. This property and the
covering by vertex translates pass to each positive-dimensional
face. Restrict the separating functionals to that face, where the
range is still positive since both endpoints occur. For the covering,
a functional exposing the face forces both summands of a doubled
point in it to belong to that face, as in \cite[Lemma 2.2]{V} and \cite[Section 6]{D}.

In particular every two-dimensional face is a parallelogram.
Indeed let $\alpha,\beta$ be consecutive interior angles in such
a polygon. Place the joining edge horizontally with the polygon
above it. A functional minimized at its left endpoint and maximized
at the right has linear part positively proportional to $(1,s)$.
Testing the two adjacent edges gives
\[
 -\cot\alpha\le s\le\cot\beta,
 \qquad \alpha+\beta\le\pi.
\]
Summing gives $2(n-2)\le n$ for an $n$-gon. A triangle fails
the covering, since twice its barycenter cannot be written as a
vertex plus a point of the triangle. With four vertices all
consecutive angle sums equal $\pi$, proving the claim. This
argument applies also to $K$ itself in dimension two.

We show by induction on dimension, starting with a segment, that a polytope is a parallelotope if both ends of each edge are antipodal in it and the translates by its vertices cover its double.
Fix any edge $[u,v]$ and project along $v-u$ to a complementary
hyperplane, with image polytope $P$. The edge is the whole fiber
over a vertex of $P$, since a functional exposing it descends to
the projection. Whenever a vertex fiber is a translate of this
edge, every neighboring vertex has such a fiber too. Indeed the
preimage in $K$ of the joining edge of $P$ is a face of dimension
at most two by exposure and the one-dimensional kernel. It has
dimension two since it contains the given fiber and projects onto
the joining edge. It is a parallelogram with the given fiber as
one side and the other fiber as its opposite side. This includes
the case where $P$ itself is a segment.
Connectivity of the edge graph of $P$ now gives the claim at every
vertex. For example, one can reach a chosen vertex by following
edges increasing a functional exposing it, since the incident
edge directions generate each tangent cone.

Take an affine functional $f$ of range $[0,1]$ on $K$ with
$f(u)=0$, $f(v)=1$. Each of these translated fibers spans that
whole interval under $f$. In the affine coordinates given by the
projection and $f$, the body lies in $P\times[0,1]$ and contains
all its vertices. Thus it is that prism. Its base is a facet,
hence a parallelotope by inheritance and induction.

Conversely the $2^d$ vertices of a parallelotope are pairwise
antipodal and one light per vertex covers its boundary.
Returning to the original $X$ proves the claimed equivalence.
\end{proof}

\section{Two successive lists}\label{sec:lists}

\begin{proof}[Proof of Theorem~\ref{four}]
Take a finite $F\subset U$. At input $t\in F$ call a label active
if no $t-q$, $q\in Q$, passes at that label. Each $q$ itself is
inactive. If $i$ is active then $t+i$ is outside $U+Q$, since
$t+i-q$ interior would imply that $t-q$ passes at $i$.

Take all active $a\in T$ at each input $w$ and reserve $w+a$.
They are distinct across all choices because $T$ is pairwise antipodal.
Write $T(t)$ for the active part of $T$ at $t$.

For $j\in R$ start an exclusion at $t_0\in F$ whenever
\[
 t_0+j=w+a,\qquad w\in F,\quad a\in T(w).
\]
Exclude $j$ also at every input reachable from $t_0$ by a sequence
of steps $i-j$ staying in $F$, where each $i$ is a neighbor of $j$
in $R$. Include the empty sequence. Retain at $t$ the active labels
of $R$ not excluded there, forming $B(t)$.

At every input $t$ reached from this start, the same $a$ is active
and $t-a$ passes at $j$. Indeed $t_0+j-a=w\in U$,
and adding $i-j$ preserves passing at $j$ since each chosen slack
there is nonnegative at $i$. For activity of $a$, fix $q\in Q$.
If $a,q$ are incompatible then $t-q$ cannot pass at both.
Otherwise take a chosen slack $f$ at $a$ with $f(w)\le f(q)$
using activity at $w$. The starting equality gives compatibility
of $a,j$ and
\[
 0<f(t_0)=f(w)-f(j)\le f(q)-f(j).
\]
Thus $f$ is among the slacks in \eqref{margin}. The total change
in $f$ is strictly less than one since both inputs are interior.
It follows that $f(t)\le f(t_0)+f(j)=f(w)\le f(q)$.
This proves activity.

Consequently
\[
 \card T(t)+m(B(t))\ge m(X)-\card Q .
\]
Indeed use the vectors $t-q$ for $q\in Q$, the vectors $t-a$ for $a\in T(t)$,
and a cover of $B(t)$. Replace each vector of the first two kinds by a light for
all targets at which it passes. This serves even the excluded active labels.

The outputs $t+j$ with $j\in B(t)$ avoid the reserved outputs by
the empty sequence, and avoid $U+Q$. At a collision $t+j=s+i$
of two retained outputs, $j$ remains active at $s$ because
$s=t+j-i$ weakly decreases all slacks at $j$. If $j$ were
excluded at $s$, the step $i-j$ would exclude it at $t$.
Indeed distinct colliding labels are neighbors. Interchanging roles
gives both inclusions. Apply Lemma~\ref{local} to the retained
outputs. Together with the reserved outputs this proves
\eqref{finite} with $b=\max(0,m(X)-\card Q)$.

For pairwise antipodal $Q$ we have $V_\mu(Q)=\card Q$.
If compatible $u,v\in R$ have exclusive outputs, then either
both are retained or any absent one's output is unused, even by
the reserved list. Thus in this case the same extra half per input
in $E$ as in Theorem~\ref{measure} is available.
Lemma~\ref{transfer} proves the measure claims. Finally the partition and slack
condition restrict to the vertices of the target hull. When every
compatible pair can be left in $R$ by a suitable choice, the
entire rigidity argument applies, choosing the partition for
the edge under consideration. If there are no compatible pairs,
disjoint open translates already give $V_\mu(X)=m(X)$ and there
is no compatible edge to exclude.
\end{proof}

\section{Choosing several targets at one input}\label{sec:several}

The rest of the paper does not use Sections~\ref{sec:collisions}--\ref{sec:lists} and concerns volume. As before $Q\subseteq X$ and $R=X\setminus Q$.
We also write $x_i$ for the position of a label $i$.

For $t\in U$ recall that $W(t)$ consists of the targets missed by all
$t-q$, $q\in Q$. They belong to $R$. Count images $t+i$ for selected
$i\in W(t)$. Every such image avoids $U+Q$. We call a coincidence of two images with different labels a \emph{collision}. If
\[
 t+i=t'+j,\qquad i\in W(t),\quad j\in W(t'),
\]
then both labels belong to both missed sets. For instance if $t-q$
illuminates $j$, so does $t'-q=t-q+i-j$, since adding $i-j$
preserves strict inward inequalities at $j$.

For later use, when $m(X)>\card Q$, selecting the first missed label in
a fixed order gives an injection by this observation. Translation
on each of the finitely many measurable pieces therefore gives
\begin{equation}\label{one}
 V(X)\ge V(Q)+1.
\end{equation}
Boundaries of the finitely many translates are null, and illumination
at a fixed point is an open condition on vectors.

\subsection{Inclusion of illuminated sets}
Write $B_i(t)$ for the labels of $X$ illuminated by $t-i$,
including $i$. Under the second condition of Theorem~\ref{order},
if $i$ precedes $j$ in $R$ and $j\in B_i(t)$, then
$B_j(t)\cap R\subseteq B_i(t)\cap R$.
Otherwise take $k\in R$ illuminated by $t-j$ but missed by $t-i$.
It differs from $i,j$. By sufficiency some member $f$ of the family with $f(k)=0$ has
$f(j)<f(t)\le f(i)$. Here $f(j)>0$, since otherwise $t-i$
could not illuminate $j$. This contradicts the order condition.

Keep each $k\in W(t)$ illuminated by no $t-l$ with $l$ earlier in
$W(t)$. From any label in $W(t)$ pass repeatedly to an earlier
label $l$ such that $t-l$ illuminates it, while possible. The sets $B_i(t)\cap R$ along
this chain increase by inclusion. It follows that the kept labels
give at least $m(X)-\card Q$ lights since they suffice to cover $W(t)$.
A collision between $t+k$ and $t'+l$ for an earlier $l$ would
put $l$ in $W(t)$ with $t+k-l$ interior, excluding $k$.
Integration as in \eqref{one} proves \eqref{inc}.

For Corollary~\ref{threelevel}, order by decreasing size of the
closed neighborhood, breaking ties arbitrarily. If $i$ precedes $j$
and $ij,jk$ are edges on three distinct labels, then $ik$ is an edge.
But a facet slack $0=f(k)<f(j)<f(i)$ places $i,k$ on opposite
supports because there are only three vertex levels. This proves
the corollary.

\subsection{A criterion using the largest violations}
We prove the first alternative of Theorem~\ref{order} in a
more general form. In this subsection work with a nonempty $R$,
the empty case of \eqref{inc} being immediate.

For each $k\in R$ take a nonempty compact family $D_k$ of supporting
slacks vanishing at $k$. Suppose for each $Y\subseteq R$ that
existence of a vector strictly positive under all the $L_f$ for
$f\in D_k$, $k\in Y$, implies existence of a common light for $Y$.
These two vectors need not be the same.
For vectors $v$ define
\[
 d_k(v)=\max\big\{0,\ \max_{f\in D_k}(-L_f(v))\big\}.
\]
Choose any set $\mathcal N$ of ordered pairs of incompatible labels of $R$,
possibly empty. At a common light $v$ of distinct $i,j\in R$,
say $i$ is preferred to $j$ if there is a $k\in R$ satisfying
one of the following conditions.
\begin{enumerate}
\item $(j,k)\in \mathcal N$ and $(i,k)\notin \mathcal N$.
\item Neither pair belongs to $\mathcal N$, $d_k(v)>0$, and every
maximizer $f$ at $k$ satisfies $0<f(i)<f(j)$.
\end{enumerate}

\begin{theorem}\label{deficit}
Suppose no two opposite preferences hold at the same common light.
Then \eqref{inc} holds, and for $Q=\varnothing$ the equality
criterion \eqref{equal} holds.
\end{theorem}

This covers the first alternative of Theorem~\ref{order} by
taking $\mathcal N$ empty and $D_k$ the normalized closure of the
sufficient family through $k$. Normalize linear parts to Euclidean
length one. The intercept is then fixed by the support condition,
so the closure is compact. Each family through $k$ must be nonempty
by sufficiency, and adding supporting slacks preserves sufficiency.
Opposing preferences would give a violation on the original family,
since the two comparisons, positivity and negativity of the
evaluations at $v$ are strict.

\begin{proof}[Proof of the bound in Theorem~\ref{deficit}]
For each $i\in W(t)$ form the vector
\[
 A_i(t)_k=
 \begin{cases}
 +\infty &(i,k)\in \mathcal N,\\
 d_k(t-i)&\text{otherwise},
 \end{cases}\qquad k\in R.
\]
Use one representative per distinct coordinatewise minimal
vector, breaking ties by a fixed order.
Omit the null sets where $\max_{f\in D_k}(-L_f(t-i))=0$
for any $i,k\in R$. These lie on the translated boundaries
of closed convex cones. Indeed an interior point of the cone
on which all evaluations are nonnegative gives strictly positive
values for each nonzero form, hence a positive minimum by
compactness. All selections are measurable by continuity of the
finite entries. The zero coordinates of any vector admit a common
light by hypothesis. Each $i$ has zero in its own coordinate,
so a representative below or equal to its vector covers it.
Thus at least $m(X)-\card Q$ representatives are selected.

Suppose $t+i=t'+j$ for distinct selected labels. Both belong
to $W(t)$ and to $W(t')$. Set
\[
 v=t-j=t'-i,\qquad w=j-i.
\]
This $v$ illuminates both labels. Where both entries are finite,
the comparison of $i$ with $j$ at $t$ compares $d_k(v+w)$ with
$d_k(v)$, and at $t'$ it compares $d_k(v)$ with $d_k(v-w)$.
Convexity gives
\[
 d_k(v+w)<d_k(v)\ \Longrightarrow\ d_k(v)<d_k(v-w).
\]
Thus a strict improvement for $i$ at $t$ persists at $t'$,
including the case of a fixed infinite entry. The reverse
statement holds starting with $j$ at $t'$.
If the vectors were equal at one input, the selected label at
the other could not improve any coordinate and minimality would
force equality there too, impossible by fixed priority. Otherwise
each selected label improves some coordinate at its selection input.

An improvement for $i$ against an infinite entry gives the first
preference test. For a finite improvement, $d_k(v)>0$ and
every maximizing $f$ has $L_f(w)>0$, hence $f(i)<f(j)$.
Since $L_f(v)<0$ and $v$ illuminates both targets, the two slacks
are positive. This gives the second preference test.
The reverse improvement similarly prefers $j$, a contradiction.
Translation on the selected regions proves \eqref{inc}.
\end{proof}

\subsection{Equality by reserving one light}

Assume $Q=\varnothing$ in either condition (2) of Theorem~\ref{order} or
Theorem~\ref{deficit}. Both conditions are inherited on restricting
the label set. In the former case discard slacks no longer meeting
a target. In the latter restrict $\mathcal N$ and keep the same families
at the remaining labels.

First suppose that $m(X')<m(X)$ for every proper subset $X'$ of $X$.
For every ordered pair $i,j$ of distinct targets there is a
supporting slack through $i$ positive at $j$. Otherwise every
light at $j$ would illuminate $i$, contradicting minimality.
The separating slack here may be any supporting slack of $K$.

Suppose that $i,j$ are compatible. Reserve the translate $K+j$
and apply the relevant selection to $W(t)=X\setminus B_j(t)$.
We retain the tests on the \emph{whole} of $X$, including the
label $j$ in the illuminated sets or as a coordinate of the
vectors. Only the set of candidate representatives changes.
The same collision proofs apply, and the representatives cover
$W(t)$ at the cost of at least $m(X)-1$ images. We show that on
an open set of inputs they suffice to cover $X$, giving at least
$m(X)$ images there, apart from the null sets already excluded.

Under condition (2) of Theorem~\ref{order} take $i$ earlier. For a common
light $v$ let $t=i+\epsilon v$ with $\epsilon>0$ small. Then
$t$ is interior, $t-i$ illuminates $j$ and $t-j$ misses $i$
strictly by the separating slack. These conditions hold on a
neighborhood. We have $B_j(t)\subseteq B_i(t)$ and $i\in W(t)$.
Following the earlier-label chain from $i$ within $W(t)$ gives
a kept label whose full illuminated set contains $B_i(t)$.
This proves the extra count.

For Theorem~\ref{deficit}, choose a common light $v$ off the
finitely many cone boundaries for the families $D_k$.
This is possible since the common lights form a nonempty open
set. Interchange the labels if necessary so that $j$ is not
preferred to $i$ at $v$. Again put $t=i+\epsilon v$.
For small positive $\epsilon$ the input is interior and
$t-j$ strictly misses $i$. Set
\[
 B=\{k:(i,k)\notin \mathcal N,\ d_k(v)=0\}.
\]
Every coordinate in $B$ is zero in $A_i(t)$, with strict positive
evaluations on its family. We claim $B_j(t)\subseteq B$ locally.
Indeed $(j,k)\in \mathcal N$ makes illumination of $k$ by $t-j$
impossible. Otherwise $(i,k)\notin \mathcal N$ by absence of the first
preference for $j$. If $d_k(v)>0$, every maximizing slack has
$f(j)>0$ since $v$ illuminates $j$. Absence of the second
preference gives a maximizing $f$ with $f(i)\le f(j)$. Hence
\[
 L_f(t-j)=f(i)-f(j)-\epsilon d_k(v)<0.
\]
Thus $t-j$ misses $k$. These finitely many strict exclusions
and the zero coordinates on $B$ persist on a neighborhood of $t$,
the latter by compactness. A selected vector below or equal to
$A_i(t)$ therefore covers $B$ as well. This proves the extra
count in the second argument too.

Integration with the reserved unit gives $V(X)>m(X)$ whenever
the minimal family has a compatible pair. For general nonempty $X$
choose an inclusion-minimal $Y\subseteq X$ with $m(Y)=m(X)$.
If $V(X)=m(X)$, heredity gives
\[
 m(X)=m(Y)\le V(Y)\le V(X)=m(X).
\]
Thus $Y$ is pairwise antipodal and $K+Y=K+X$, since the nested
finite unions of equal volume are closures of their interiors.
Cancelling the support function of $K$ gives $\conv Y=\conv X$.
Each point of $Y$ is a vertex, as is seen by adding the
functionals separating it maximally from each other member via
opposite supports. Singletons are immediate. Hence $Y=P$, the vertex set of $\conv X$.
Conversely when $P$ is pairwise antipodal and $K+P=K+X$, the
volume ratio equals $\card P$. At least $\card P$ lights are necessary and
one per vertex suffices by convex combinations.
This proves \eqref{equal}.

Finally, under the two-value hypothesis condition (2) of Theorem~\ref{order}
holds in any order. If equality holds then $P$ is pairwise
antipodal. In a convex representation of $x\in X$ by $P$, every
slack in the family is constant on the positive-weight terms,
since $f(x)$ is an endpoint of its range on $X$. Two distinct
such terms would therefore have identical lighting cones,
contrary to antipodality. Thus $X=P$. The converse follows
from \eqref{equal}, proving Theorem~\ref{binary}.

\section{Counting on an integer grid}\label{sec:grid}

For a finite tuple family, a tuple is minimal if no different tuple
is weakly smaller in every coordinate. Count identical minimal
tuples only once. We will use the following elementary devices
for both polynomial arguments.

\begin{lemma}\label{grid}
Suppose $V(X)-V(Q)<r$ for a positive integer $r$. Index the labels
of $R$ by $1,\ldots,N$, write $e_k$ for the coordinate vectors
of $\Z^N$, and fix arbitrary real columns $v_k$ of length $r$.
There exist $w\in\R^d$ and a nonzero, finitely supported family
$g_n\in\R^r$ indexed by $\Z^N$ such that, writing
$t_n=w+\sum n_k x_k$,
\[
 g_n\ne0\ \Longrightarrow\ t_n\in U,\qquad
 \sum_k v_k\cdot g_{m-e_k}=0\quad\text{if }t_m\notin U+Q.
\]
\end{lemma}
\begin{proof}
Use inputs $n$ in $[-b,b]^N\cap\Z^N$ with $t_n\in U$.
Count distinct output indices $m=n+e_k$ with
$t_m\notin U+Q$. Integrating over offsets $w$ gives input
count $(2b+1)^N\vol K$ for integer $b$, and output count at most
$(2b+2)^N(V(X)-V(Q))\vol K$. Indeed the outputs belong to
$[-b,b+1]^N$ and project into $(K+X)\setminus(U+Q)$.
For large $b$ some offset gives fewer outputs than $r$ times
the inputs. Thus the homogeneous scalar equations have a nonzero
solution on the inputs, extended by zero. We count distinct
indices even if some project to the same point.
\end{proof}

\begin{lemma}\label{pareto}
Suppose any $r$ of the $N\ge r$ columns $v_k$ are independent.
Fix real tuples $D(k)$ of the same length and margins $b(n)$
satisfying
\[
 b(n+e_l-e_k)=b(n)+D(k)-D(l).
\]
For $b(n)\ge0$ coordinatewise, suppose two lists of scalars
$(a_k(n))_k,(a'_k(n))_k$ represent the same vector in the columns
$v_k$. Suppose they differ at only finitely many such indices,
and that on each move $n'=n+e_l-e_k$ staying in this region,
\[
 a_l(n')-a'_l(n')=a_k(n)-a'_k(n).
\]
If the lists differ anywhere in the region, at least $r+1$
distinct tuples $D(k)$ are minimal.
\end{lemma}
\begin{proof}
Give the coordinate vectors distinct weights with higher weight
for a strictly smaller tuple in the partial order.
Maximize this linear functional on the indices of disagreement.
At least $r+1$ columns differ there. For any such $k$,
a move to a higher-weight $l$ with $D(l)\le D(k)$ would preserve
disagreement and increase the functional. Thus each differing
column is a highest-weight representative of a distinct minimal tuple.
\end{proof}

\section{Three units from supporting normals}\label{sec:three}

Call a set of targets \emph{blocked} if no one direction illuminates all of them.

Assume $m(X)\ge3$ and $V(X)<3$. In Lemma~\ref{grid} use
$Q=\varnothing$, $r=3$ and columns any three of which are
independent, for example $(1,z_k,z_k^2)$ for distinct real $z_k$.
With independent variables $Z_k$ and Laurent monomials $Z^n$,
form the vector polynomials
\[
 F=\sum_k v_k Z_k,\qquad g=\sum_n g_n Z^n.
\]
Then $F\cdot g=0$ identically. Write $g=F\times H$ for a Laurent
polynomial vector $H$. To verify existence, clear negative
powers in $g$ and change variables linearly so the three entries
of $F$ are the first three variables $A,B,C$. Modulo $A$ the last
two components of the cleared vector have the form $(CP,-BP)$
by coprimality. Subtract the cross product of $F$ with $(P,0,0)$
using a polynomial lift of $P$. The last two components are now
multiples of $A$ and can be matched by a cross product with
first input component zero. The dot product identity forces
agreement of the first component as well. Undo the change and
the clearing of monomials.

\subsection{A scalar on a union of spherical caps}
For unit $u$ put $M(u)=\max_k u(x_k)$. For each grid index $s$ let
\[
 \Omega_s=\{u:u(t_s)+2M(u)\ge h_K(u)\}.
\]
There are locally constant scalars $c_s$ on $\Omega_s$, identically
zero except for finitely many $s$, such that
\begin{equation}\label{caplocal}
 H_n=\sum_k v_k c_{n-e_k}(u)
 \quad\text{whenever }u(t_n)+M(u)\ge h_K(u).
\end{equation}
All values on the right are defined by $u(x_k)\le M(u)$.

To prove this fix $u$. Give coefficients of $H$ and $g$ at index
$n$ height $u(t_n)$, and terms of $F$ height $u(x_k)$.
If the highest part of $H$ has height $D$ with
$D+M(u)\ge h_K(u)$, its cross product with the highest part of
$F$ vanishes since $g$ is supported over $U$. It therefore
equals that highest part of $F$ times a scalar Laurent polynomial.
Indeed the vectors are proportional over the fraction field, and
the three leading-vector entries of $F$ have no common nonunit
factor. For a single leading monomial this is immediate.
Otherwise two independent linear combinations of the entries are
coprime linear forms, by pairwise independence of the columns.
This also gives coprimality in the Laurent ring. The scalar has
pure height $D-M(u)$, using the offset $w$ in its heights,
as is seen by separating its distinct height components.

Subtract $F$ times this scalar from $H$. This preserves $g$ and
removes the highest part. The process ends with a scalar Laurent
polynomial $P$ such that every term of $H-FP$ has height strictly
below $h_K(u)-M(u)$. Indeed a new term descends by one of the
finitely many positive gaps $M(u)-u(x_k)$, so only finitely
many heights above the cutoff are reachable from the original
support. If no gap is positive each step only removes terms.

For $u\in\Omega_s$ set $c_s(u)=P_s$. Such coefficients are unique.
A difference of two possible polynomials with any term of height
at least $h_K(u)-2M(u)$ would give, after multiplication by $F$,
a nonzero highest part at or above the cutoff. The same $P$
works in a neighborhood of $u$ by the strict inequalities on the
finite support of $H-FP$. This gives local constancy and, by a
finite subcover of the sphere, finite support in $s$.
Reading the high coefficients yields \eqref{caplocal}.

Write $p=-t_s$. The set $\Omega_s$ is the union of the caps
\[
 C_s(i)=\{u:u(2x_i-p)\ge h_K(u)\}.
\]
Each nonempty cap is connected, being the spherical section of
a convex cone with no antipodal pair. Call its constant value
$c_s(i)$. Two caps meet exactly when the segment between
their two defining points misses $U$, by separation.

\subsection{Normalizing the scalar}
At each $s$ at most one scalar value has a blocked set of labels
among its nonempty caps. Indeed, suppose two such families
$A,B$ have different values. For each $i\in A$, $j\in B$ the
segment between $2x_i-p$ and $2x_j-p$ meets $U$.
For a blocked family $A$ there are affine functions $f_i$
nonnegative on $K$, with $f_i(x_i)=0$ and $\sum_{i\in A} f_i=1$
identically. To see this take a finite convex combination of
unit supporting normals through these targets giving zero, by
strict separation. Indeed the union of unit normals at the
finitely many labels of the family is compact. If its convex hull
excluded zero, a strictly separating functional would supply a
common light. Group the weighted slacks
by label and divide by their constant sum, positive at any interior
point. Some of the $f_i$ may be zero. Take analogous functions $b_j$ on $B$.

Keep indices with $f_i(p)>0$ and $b_j(p)>0$ on their respective
sides. A retained function is not zero, so it is strictly positive on $U$. An interior point at fraction $\lambda$ towards $2x_j-p$
gives
\[
 2\lambda f_i(x_j)>f_i(p),\qquad
 2(1-\lambda)b_j(x_i)>b_j(p).
\]
Thus $0<\lambda<1$. Multiply the resulting lower bounds for
$2f_i(x_j)$ and $2b_j(x_i)$ by $b_j(p)$ and $f_i(p)$,
respectively. Adding gives strictly more than $4f_i(p)b_j(p)$.
Sum over all retained pairs. Since the retained $f_i(x_j)$ sum
to at most one for fixed $j$, and likewise for $b_j(x_i)$ at
fixed $i$, the retained sums $A_0,B_0$ at $p$ satisfy $2(B_0+A_0)>4A_0B_0$, impossible since both
are at least one.

Subtract at each $s$ the value with a blocked label set when it
exists, and otherwise subtract zero. These constants are the
coefficients of a finite Laurent polynomial. Subtracting $F$ times
it from $H$ preserves \eqref{caplocal} for the adjusted scalars and
does not change $g$.

\subsection{Comparison of two witnesses}
At any grid input $n$ the labels missed by the single vector $t_n$
form a blocked set, since otherwise two lights would serve $X$, while $m(X)\ge3$. For each missed $i$ choose a unit outward
normal $u$ at $i$ with $u(t_n)\ge0$, called a \emph{witness} at $i$. It belongs to $C_{n-e_k}(i)$
for every $k$, hence
\[
 H_n=\sum_k v_k c_{n-e_k}(i).
\]
For two missed labels $i,j$ with witnesses $u,u'$, apply
Lemma~\ref{pareto} with
\[
 b(n)=(u(t_n),u'(t_n)),\qquad
 D(k)=(h_K(u)-u(x_k),h_K(u')-u'(x_k)).
\]
Throughout the common nonnegative region the same two labels
remain missed with these witnesses. The scalar lists have finite
support and the difference is inherited because
$n+e_l-e_k-e_l=n-e_k$.
If the first coordinate of $D(k)$ takes at most three values, at most three
distinct pairs are minimal, one per first coordinate. The two
lists then coincide.

By balance, some such first witness exists at every $n$.
Consequently the lists coincide over the entire blocked set.
Every common entry must be zero by the normalization. This gives
$H=0$, contrary to $g\ne0$, proving the first assertion of
Theorem~\ref{levels}.

For the second, an incompatible pair $Q$ gives $V(Q)=2$
and \eqref{one} applies. Otherwise the opposite supporting plane
of each facet meeting $X$ contains no target, so the facet normal
takes at most three values on $X$. The normals of these facets
are balanced since strict separation would give one common light.
This proves the second assertion.

\section{Two additional units outside a fixed list}\label{sec:two}

In this section $Q\subseteq X$ is nonempty, $R=X\setminus Q$ and
$m(X)\ge \card Q+2$. For arbitrary $t\in\R^d$ let $W(t)$ again be the labels
in $R$ missed by all $t-q$ with $q\in Q$. For $t\in U$
this set is blocked since the vectors $t-q$ serve $Q$.
At $i\in W(t)$ choose for each $q\in Q$ a unit outward normal $u_{iq}$ at $i$
with $u_{iq}(t-q)\ge0$. We call these normals witnesses at $i$. They may differ for different $q$.
For $k\in R$ put $D_i(k)=(u_{iq}(x_i-x_k))_{q\in Q}$.

\begin{theorem}\label{multi}
Let $Q\subseteq X$ be nonempty with $m(X)\ge\card Q+2$. On $W(t)$ join $i,j$ when some choices of witnesses give at most
two distinct minimal tuples among $(D_i(k),D_j(k))$, $k\in R$.
If this graph is connected for every $t\in U$, then
$V(X)\ge V(Q)+2$.
\end{theorem}

For example, suppose at each input each missed target admits a
single witness valid against all the reference lights, and one
such witness takes at most two values on $R$. Then that label
joins all the others, by counting minimal pairs as before.

\begin{proof}
Suppose the inequality fails. Use Lemma~\ref{grid} with $r=2$,
now indexing only $R$, and with $(-z_k,1)$ for distinct real $z_k$ in place of the columns $v_k$ there. From now on $v_k=(1,z_k)$. The scalar equations
then read
\[
 \sum_k\det(v_k,g_{m-e_k})=0\quad
     (t_m\notin U+Q).
\]
At indices $n$ with $i\in W(t_n)$
define $H_i(n)$ to be the first coordinate of $g_n$ minus
$\sum_{k\ne i}H_i(n+e_i-e_k)$. Start with zero above the largest
$i$-coordinate of the support of $g$ and descend. This is
well-defined because every step $e_i-e_k$ preserves the miss at
$i$, by the witness inequalities. In fact
\begin{equation}\label{plane}
 g_n=\sum_k v_k H_i(n+e_i-e_k).
\end{equation}
The first coordinates agree. At $m=n+e_i$ the determinant equation
holds since $i$ is missed. The proposed right sides satisfy it too,
by cancellation of the terms indexed by $(k,l)$ and $(l,k)$.
All terms other than that in the determinant against $v_i$ already
agree by descending induction. This proves \eqref{plane}.
The recurrence for $H_i$ does not involve the chosen witnesses. Hence the list at $i$ is the same
for every edge of the graph at $i$, also when different edges use different witnesses.

If $H_i(n+e_i-e_k)\ne0$, the recurrence reaches a support input
of $g$ projecting to
\[
 x_i+(t_n-x_k)+\sum_l c_l(x_i-x_l)\in U
 \qquad (c_l\text{ nonnegative integers}).
\]
Averaging this point with $c_l$ copies of each $x_l$ gives an
interior point, so $t_n-x_k$ lights $i$.

We need finiteness for fixed witnesses. Let $\Gamma_i$ consist of
the indices with all margins $u_{iq}(t_n-q)$ nonnegative.
Use their sum as height. A step $e_i-e_k$ increases it by
the sum of the entries of $D_i(k)$. Let $J$ consist of the
labels with $D_i(k)=0$. These steps and their negatives preserve
every margin.

Use the polynomial notation of Section~\ref{sec:three} with the present planar
columns, and write $F_J=\sum_{k\in J}v_kZ_k$. Start with $G=g$.
Let $B$ be the highest part of $G$ restricted to $\Gamma_i$, when
this restriction is nonzero. Then $\det(F_J,B)=0$ identically.
Indeed in the equations at $m=n+e_i$ on that height in $\Gamma_i$,
terms outside $J$ sample higher terms in $\Gamma_i$ and vanish.
Every possible product term at $m=a+e_j$ with $j\in J$ and $a$ in the support of $B$
is tested at $n=a+e_j-e_i$ since the steps inside $J$ are reversible
there.

As before, $B=F_J L$ for a scalar Laurent polynomial $L$,
by coprimality or the single monomial case. Each exponent $s$
of $L$ has $s+e_i$ in $\Gamma_i$ at the chosen height. Indeed split
$L$ by the tuple of margins at $s+e_i$. Multiplication by $F_J$
carries each part to its own tuple, injectively.
Replace $G$ by $G-FL$. This preserves the determinant equations
and adds only lower terms inside $\Gamma_i$ after removing $B$.
As heights there are nonnegative and there are only finitely
many positive decrements, the process terminates.
For the sum $P$ of these scalar polynomials we get
$g_n=\sum_k v_k P_{n-e_k}$ on $\Gamma_i$.
The first coordinate now gives $H_i(n)=P_{n-e_i}$ there by
descending induction starting above the finite supports of $g$ and $P$.
In particular $H_i$ is finitely supported
on $\Gamma_i$.

For an edge $ij$ fix the two families of witnesses. In
Lemma~\ref{pareto} use the combined margins defining
$\Gamma_i\cap \Gamma_j$ and tuples $(D_i(k),D_j(k))$. The lists in
\eqref{plane} have finite support there and their differences
are inherited under each permitted move. Hence the lists coincide.
At any support input of $g$, connectivity now makes all lists
identical. A nonzero entry $k$ of the common list would make
$t_n-x_k$ illuminate the entire blocked set $W(t_n)$,
a contradiction.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}\raggedright
\bibitem{AHZ} D. Aiger, S. Har-Peled and G. \v{Z}u\v{z}i\'c, \emph{Hadwiger's covering
conjecture in three dimensions}, \href{https://arxiv.org/abs/2611.32334}{arXiv:2611.32334} (2026).
\bibitem{V} S. Artstein-Avidan, T. Falah and B. A. Slomka,
\emph{Vertex generated polytopes}, Pure Appl. Funct. Anal. \textbf{10} (2025), no.~5, 1171--1192.
Lemmas are numbered as in \href{https://arxiv.org/abs/2407.20604v1}{arXiv:2407.20604v1}.
\bibitem{Bo} V. G. Boltyanski, \emph{The problem of illuminating the boundary of a convex body},
Izv. Mold. Fil. Akad. Nauk SSSR (1960), no.~10 (76), 77--84 (in Russian).
\bibitem{D} D. Goel, \emph{Hadwiger's (1957) Illumination Conjecture Holds for Polytopes Where No Direction Illuminates Three Vertices},
preprint (2026), \href{https://doi.org/10.5281/zenodo.25705722}{doi:10.5281/zenodo.25705722}.
\bibitem{P} D. Goel, \emph{A Volume Form of Hadwiger's (1957) Illumination Bound Holds for Every Finite Set in a Product of Ellipsoids},
preprint (2026), \href{https://doi.org/10.5281/zenodo.25710556}{doi:10.5281/zenodo.25710556}.
\bibitem{GM} I. Ts. Gohberg and A. S. Markus, \emph{A problem on covering of convex figures by similar figures},
Izv. Mold. Fil. Akad. Nauk SSSR (1960), no.~10 (76), 87--90 (in Russian).
\bibitem{Go} Y. Gorodzha, \emph{Fractional illumination and the optimal exponential rate in
Hadwiger's covering conjecture}, \href{https://arxiv.org/abs/2609.23913v1}{arXiv:2609.23913v1} (2026).
\bibitem{H} H. Hadwiger, \emph{Ungel\"oste Probleme, Nr. 20}, Elem. Math. \textbf{12} (1957), 121.
\bibitem{Ko} S. Korsky, \emph{Illuminating convex bodies with $O(d2^d)$ directions}, Hexagon 2612.07713v1 (2026).
\bibitem{L} F. W. Levi, \emph{\"Uberdeckung eines Eibereiches durch Parallelverschiebung seines offenen Kerns},
Arch. Math. (Basel) \textbf{6} (1955), 369--370.
\bibitem{S} A. Schejter, \emph{Illumination of finite boundary sets
and convex bodies with prescribed cube corners}, \href{https://hexagonmath.org/pdf/2612.01032v1}{Hexagon 2612.01032v1} (2026).
\end{thebibliography}
\end{document}